%% file: main.tex
\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace,amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[hidelinks,pdftitle={Rerouting when the news is late},pdfauthor={Sebastian Senge}]{hyperref}
\usetikzlibrary{arrows.meta,calc}
\newtheorem{theorem}{Theorem}
\newcommand{\Lam}{\Lambda}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\osc}{\mathrm{osc}}
\newcommand{\pos}[1]{\left(#1\right)^{+}}
\newcommand{\hops}{\mathrm{hops}}
\title{Rerouting when the news is late:\\ growing circles, regions and one centre}
\author{Sebastian Senge\\ Independent Researcher}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A road closes, and the junctions of the network have to send traffic another way. The news of the closure travels one road per round, so every junction decides on information that is as old as its distance. We study what this delay costs, and where to decide. Flow is fluid, crosses the network within a round, and overload has a price.
(1)~On every network a rule that plans by nested regions, each with news as old as the region is large, loses at most twice the age of the whole network times the total weighted change of the capacities, if the ages at least double from level to level. No rule can avoid a loss proportional to the age: on some networks every rule loses in the mean at least a quarter of the distance times the change on some sequence.
(2)~One centre that computes all plans can lose more than the regions by a factor that grows linearly with the length of the network.
(3)~Old news can be worse than none. For one road that is rarely closed we give the exact age from which this happens, and a rule that weighs old news and is on average never worse than any fixed routing.
(4)~For closures one at a time, a rule without any regions has at most the planned loss of every tree of regions: repair circles around the closed road that grow by one road per round. For given frequencies of the closures the mean loss of the best tree is within a factor $O(\log n)$ of theirs.
(5)~If vehicles carry their route and one road changes, rerouting at the first informed junction is best among all rules with the same routes before whose junctions act on news of roads, not on passing vehicles. If the number of closed roads is not known, no rule is within a constant factor of the best ones for each number.
(6)~If a second road closes before the news of the first is known everywhere, reacting fully to each can be worse than waiting by any factor.
We also treat changes in one round and blocking queues.
\end{abstract}

\section{Introduction}

When a road closes, the junction in front of it knows at once. A junction ten roads away learns of it later, and a control centre at the other end of the city later still. By the time instructions come back, the situation may have changed again. Two answers are common in practice: let one centre with a view of the whole network plan everything, or let every junction act on its own. Between them lie plans by regions, in which a hierarchy of areas shares the work.

This paper asks what the delay itself costs. We leave computing time, message sizes and wrong measurements aside and keep one effect: news travels one road per round, for everybody, and so does every instruction. The question is then which junction should act on which news.

The answer that runs through all results is that \emph{the age of the news at the place of the decision} is what counts, and that a change should first be repaired close to where it happens. A large region or a centre finds better plans, but with older news. The rules below combine both: small areas react first, and larger ones correct them later.

\paragraph{Results.}
Unless stated otherwise, flow is fluid with a price $\Lam$ per unit of overload; the model is in Section~\ref{sec:model}. The \emph{excess} of a rule in a round is its cost minus the least possible cost in that round.
\begin{itemize}
\item \emph{Regions on any network (Theorem~\ref{thm:regions}).} A tree of nested regions, in which each region uses news as old as the region is large and plans only the flow over the borders of its parts, has total excess at most $2A\cdot\Var$ if the ages at least double from level to level. Here $A$ is the largest age and $\Var$ the total weighted change of the capacities. For every distance $d$ there is a network on which every rule loses in the mean at least $(d/4)\cdot\Var$ on some sequence. On networks of nested detours with random changes, and detours that cost between a quarter and three quarters of the overload price, the regions are within a factor of 4 of every rule.
\item \emph{One centre (Theorem~\ref{thm:centre}).} On a chain of $M$ networks with a detour each, a centre has at least $(M-1)(M-2)/(2M)$ times the expected excess of the regions, wherever it is placed.
\item \emph{Weighing old news (Theorem~\ref{thm:weigh}).} For a road that closes and opens at random, and is closed so rarely that the detour does not pay without news, following the news is worse than ignoring it exactly from a certain age on. For rare, long closures this age is $\log(\Lam/e)$ times the mean closure length, with $e$ the extra cost of the detour. A rule that weighs news by the chance that it still holds is on average never worse than any fixed routing, on every network.
\item \emph{Growing circles (Theorem~\ref{thm:circles}).} If single roads close one at a time, repair circles that grow by one road per round have in every round at most the planned excess of every tree of regions. For given frequencies of the closures the mean loss of some tree is within $O(\log n)$ of that of the circles on a network with $n$ nodes, and on street grids no tree is better in order.
\item \emph{Every rule (Theorem~\ref{thm:every}).} If vehicles carry their route and one road changes, the first informed node on the way should give the new route. This has in every round at most the excess of every rule with the same routes before the change whose nodes act on news of the roads and not on the vehicles that pass. For signposts by destination, and for an unknown number of closures, there is no such rule, not even up to a constant factor. For a known list of cases a linear program gives the best rule among those in which vehicles carry the news of the nodes they have passed and visit no node twice (Theorem~\ref{thm:known}).
\item \emph{Changes in different rounds (Theorem~\ref{thm:rounds}).} If a second road changes before the news of the first is known everywhere, acting fully on each change can be worse by any factor than waiting until the news is known everywhere. If at most $m$ changes fall into the time $D$ that news needs through the network and each of them moves only the share $1/m$ of the vehicles, the total loss keeps the bound $D\cdot\Var$ of waiting on every network, and a change that stays alone gets at least the share $1/m$ of the gain. On some networks no rule can have both nearly the full gain for single closures and safety up to a constant factor.
\item \emph{News faster than vehicles (Theorem~\ref{thm:fast}).} If news needs $\kappa$ times the driving time, a single vehicle drives at most the share $\kappa/(1+\kappa)$ of the way to one closed road in vain, and at most one road more. News carried in vehicles can help only if $\kappa>1$.
\item \emph{Extensions.} For $m$ changes in one round, circles that touch are merged, at the price of a factor of at most $2m+1$ (Theorem~\ref{thm:merged}). For roads with storage, a junction that turns off all excess traffic itself is never blocked by the queue if news is at least as fast as the backward wave of a jam, at any distance (Theorem~\ref{thm:queue}).
\end{itemize}

\begin{figure}[t]
\centering
\input{fig/circles}
\caption{A closed road (crossed out) in a street grid. (a)~Regions: a road belongs to the area in which it starts. The closed road crosses a border of high level (thick), so the repair around the blocks has to wait until the news has reached all of the large region that holds both areas. Dashed: a border of lower level. (b)~Circles: after one round the inner circle, after two rounds the outer one replans. The outer circle holds the ways around both blocks.}
\label{fig:circles}
\end{figure}

\paragraph{Related work.}
The value of fresh local against older global observations is studied in~\cite{MK} for quadratic team costs and random signals. For spatially invariant linear systems in which news needs time for the distance, optimal controllers can be computed by convex optimization~\cite{BV}, and for linear consensus systems, delays that grow with the number of links can favour sparse controllers~\cite{BJS}. These works concern linear dynamics; here the state is a flow with capacities. For queues at servers it is known that old load reports can be worse than none~\cite{Mitz} and that it helps to weigh them by their age~\cite{Dahlin}. The repair of a distributed output in a time that depends on the number of faults goes back to~\cite{KP}. Routes that are fixed in advance for link failures, with bounds on the load, are studied in~\cite{PST}. The trees in Theorem~\ref{thm:circles} are built by the random partitions of~\cite{FRT}. The speed of news between vehicles and that of a jam wave are compared by simulation in~\cite{KimP}. To our knowledge, bounds for the rerouting of flow with capacities under news that travels with the distance have not been given before.

\section{Model}\label{sec:model}

A directed network with $n$ nodes is connected if directions are ignored and has no road from a node to itself. Road $a$ has a cost $c_a>0$, its free-flow time. There are any number of origins and destinations with constant demand, and each destination can be reached from its origins. In round $k$ the capacity left for this demand on road $a$ is $R_a(k)\ge 0$. Flow is fluid and crosses the network within a round. With $F_a(k)$ the flow on road $a$, summed over the destinations, the cost of round $k$ is
\begin{equation}\label{eq:cost}
\sum_a c_aF_a(k)+\Lam\sum_a\pos{F_a(k)-R_a(k)},
\end{equation}
with a price $\Lam>0$ per unit of overload. The \emph{excess} of a round is~\eqref{eq:cost} minus its least value over all flows for the demand. The \emph{total weighted change} is $\Var=\Lam\sum_a\sum_{k\ge1}|R_a(k)-R_a(k-1)|$.

\paragraph{News.}
The node at the start of road $a$ sees $R_a(k)$ in round $k$. A node that is $j$ hops away from it knows the values up to round $k-j$; hops count along a shortest way, and news may cross a road in both directions. All nodes know the network, the demand, $\Lam$ and $R(0)$, and $R(j)=R(0)$ for $j<0$. The lengths of messages, memory and computation are not limited.

\paragraph{Rules.}
A \emph{rule} fixes for each node, round and destination how the flow that reaches the node is divided among the roads that leave it, such that all demand arrives. The division in round $k$ may depend on what the node knows of the capacities, on the flows that have reached it up to round $k$, on everything other nodes knew when they sent it a message, at one road per round, and on random bits that are independent of $R$. ``Every rule'' means every rule of this kind.

\paragraph{Regions.}
A \emph{tree of regions} is a tree of sets of roads. The root $I_0$ holds all roads, the children of a region are a partition of it, and the leaves are single roads. A node belongs to a region if one of its roads does. The \emph{age} $A_I$ of a region with more than one road is the largest number of hops from a node of $I$ to the start of a road in $I$. A part of a region has at most its age.

The \emph{border plan} $\beta_J$ of a set $J$ of roads says, for each destination and each node of $J$, how much more flow leaves the node over roads of $J$ than arrives over roads of $J$. Let $f_J(\beta;R)$ be the least value of~\eqref{eq:cost} on the roads of $J$ over all flows on $J$ with border plan $\beta$. Overload is allowed at a price, so which plans can be met does not depend on $R$.

\paragraph{Rule of nested regions.}
In round $k$ the plans are fixed from the root down; the plan of the root is the demand. A region $I$ with plan $\beta_I$ takes a flow on its roads that is best for $R_a(k-A_I)$, $a\in I$, with a fixed choice among equals. This flow gives the plans of its children. The plan of a single road is its flow. Every node of $I$ knows $R_a(k-A_I)$ for all roads of $I$, and it belongs to all regions above $I$. So all nodes of $I$ find the same plan without further messages, and the planned flows add up to a flow that meets the demand.

A node divides the flow that really reaches it in the planned proportions. If plans of different age leave a circulation that no demand feeds, it does not arise, and the real flow has at most the planned flow on every road.

\section{Regions and one centre}\label{sec:regions}

For a region $J$ let $\osc_J(k)$ be the oscillation (maximum minus minimum) of $f_J(\beta;R(k))-f_J(\beta;R(k-1))$ over all \emph{possible} plans $\beta$ of $J$. The only possible plan of the root is the demand; the possible plans of a child $J$ of $I$ are those that flows on $I$ with a possible plan of $I$, and without a directed cycle for any destination, have on $J$.

\begin{figure}[t]
\centering
\input{fig/nested}
\caption{Nested detours for $m=2$ with $d_1=1$ and $d_2=3$. The road $z$ closes and opens at random. The nearer junction $s_1$ learns of it after $d_1$ rounds, the further one after $d_2$ rounds.}
\label{fig:nested}
\end{figure}

\paragraph{Nested detours.}
Let $1\le d_1<\dots<d_m$ be integers, $b_i>0$ with $\sum_ib_i=W$, and $\Lam/4\le e_i\le3\Lam/4$. A main route leads from $s_m$ through $s_{m-1},\dots,s_1$ to the start of its last road $z$, which ends in $t$; the node $s_i$ lies $d_i$ roads before the start of $z$ (Figure~\ref{fig:nested}). From $s_i$ a detour $B_i$ of $d_i+1$ roads leads to $t$. It costs $e_i$ more than the main route from $s_i$ to $t$. The demand is $W$ from $s_m$ to $t$. All capacities are $W$, except $b_i$ on the roads of $B_i$ and $WS$ on $z$, where $S\in\{0,1\}$ is a fair coin that is thrown anew after every $d_m$ rounds.

\begin{theorem}[Regions on any network]\label{thm:regions}
\leavevmode
\begin{enumerate}
\item For every tree of regions and every sequence $R$,
\begin{equation}\label{eq:regions}
\text{total excess}\;\le\;\sum_I A_I\sum_{k\ge1}\;\sum_{J\text{ child of }I}\osc_J(k),
\end{equation}
over all regions $I$ with more than one road, and $\osc_J(k)\le\Lam\sum_{a\in J}|R_a(k)-R_a(k-1)|$.
\item If $A_I\ge2A_J$ for every child $J$ of $I$ with more than one road, the total excess is at most $2A_{I_0}\cdot\Var$.
\item On nested detours every rule, also a randomized one, has expected excess at least $\frac{\Lam}{8}\sum_id_ib_i$ per throw of the coin from the second throw on. The regions $I_m\supset\dots\supset I_1$, where $I_i$ holds the roads between $s_i$ and $t$, have at most $\frac{\Lam}{4}\sum_i(d_i+1)b_i$ from the third throw on, so at most 4 times as much as every rule.
\item For every $d\ge1$ there is a network such that for every rule and every $N\ge1$ there is a sequence with $\Var\le N\Lam W$ and expected total excess at least $N\Lam Wd/4$, so at least $(d/4)\cdot\Var$ if $\Var>0$.
\end{enumerate}
\end{theorem}

By~\eqref{eq:regions} a change costs the age of a region only at those levels at which it still matters: if a small region can absorb the change by a detour of its own at little extra cost, the oscillation at the levels above is small. Part~2 says that the bound for all levels together is at most twice that for a single plan of the whole network. Part~4 shows that a loss in proportion to the distance cannot be avoided.

On nested detours the regions can also be compared with a single plan of the whole network. That plan uses an old coin in all $d_m$ rounds after a throw and has an expected excess of $\frac\Lam4d_mW$ per throw, from the third throw on. By the proof of part~3 the regions have at most $\frac\Lam4\sum_i\min(d_i+1,d_m)\,b_i$. This is less as soon as $d_i+1<d_m$ for some $i$.

For the comparison with a centre, put $M$ networks of nested detours with $m=1$, $d_1=h-1\ge1$ and $e_1=\Lam/2$ in series. Each has its own road $z$ with its own coin; the coins are independent and thrown anew after every $Mh$ rounds. The regions are the $M$ single networks below the root.

\begin{theorem}[One centre]\label{thm:centre}
Let $M\ge3$. Suppose that all splits are computed at one node from the news that has reached it, and are sent back at one road per round. Then the expected excess per throw, from the third throw on, is at least $\frac{(M-1)(M-2)}{2M}$ times that of the regions, wherever that node is. For $M\ge5$ this is more than~1.
\end{theorem}

The centre loses because every message has to travel there and back, while each region decides on the spot. The theorem is about a centre that sends plans. A centre that sends tables for all cases in advance, on which the junctions act with their own news, is not a centre in this sense.

\section{Old news can be worse than none}\label{sec:weigh}

The rule of Section~\ref{sec:model} takes every old value as if it were the present one. Now $R$ is a random process whose law all nodes know and that does not depend on the flows. The \emph{common news} $\mathcal S_I(k)$ of a region $I$ consists of all $R_a(j)$ with $j\le k-A_{I'}(a)$, for $I$ itself and all regions $I'$ above it and all roads $a$ in $I'$, where $A_{I'}(a)$ is the largest number of hops from a node of $I'$ to the start of $a$. All nodes of $I$ know it, and it is contained in $\mathcal S_J(k)$ for every part $J$ of $I$.

\paragraph{Weighed rule.}
Plans are fixed from the root down as before, but region $I$ takes, among all flows on its roads with plan $\beta_I$, one with the least
\begin{equation}\label{eq:weigh}
\sum_{a\in I}\Bigl(c_aF_a+\Lam\,\E\bigl[\pos{F_a-R_a(k)}\,\big|\,\mathcal S_I(k)\bigr]\Bigr),
\end{equation}
with a fixed measurable choice among equals that depends only on $I$, $\beta_I$ and $\mathcal S_I(k)$. If a road is open with $R_a=C_a$ or closed with $R_a=0$, and closed with probability $\pi_a$ given the news, its term is $c_aF_a+\Lam\pi_aF_a+\Lam(1-\pi_a)\pos{F_a-C_a}$.

A \emph{fixed routing} is a flow that does not depend on $R$. The \emph{single plan} is the weighed rule with the root as the only region with more than one road.

\begin{theorem}[Weighing old news]\label{thm:weigh}
\leavevmode
\begin{enumerate}
\item Let the flow $W$ have two ways, one over a road $z$ and a detour that costs $e$ more, $0<e<\Lam$, and let all other roads have room for $W$. Let $z$ be open, with room for $W$, or closed, with $R_z=0$, as a stationary Markov chain that closes with probability $\alpha>0$ and opens with probability $\gamma>0$ per round, $\alpha+\gamma<1$. Put $p=\alpha/(\alpha+\gamma)<e/\Lam$ and $r=1-\alpha-\gamma$. Per round $k\ge A$ and unit of flow, with news of age $A$, following the news has mean excess $\Lam p(1-p)(1-r^A)$, ignoring it has $(\Lam-e)p$, and the weighed rule has the smaller of the two. Late news is worse than none if and only if $A>A^*$ with
\begin{equation}\label{eq:astar}
A^*=\log\frac{1-p}{e/\Lam-p}\Big/\log\frac1r .
\end{equation}
For closures of mean length $\ell=1/\gamma$ and $p\to0$, $A^*/\ell\to\log(\Lam/e)$ as $\ell\to\infty$.
\item On every network, for every law of $R$ and in every round, the expected excess of the weighed rule is at most that of every fixed routing, and at most that of every rule by which all nodes follow one plan computed from $\mathcal S_{I_0}(k)$.
\item If regions whose parts are all single roads are divided into further regions, once or repeatedly, the expected excess of the planned flows does not increase in any round. So nested regions with the weighed rule are never worse on average than a single plan.
\end{enumerate}
\end{theorem}

If the detour costs half the overload price, a report of a rare, long closure is worth following for $\log2\approx0.69$ times the mean closure length, and should be ignored after that. In a tree of regions the same report is still fresh for the junctions nearby and already expired for those far away.

Two limits should be kept in mind. A new region \emph{between} a region and parts that are already divided can raise the mean excess, since it plans without knowing what its parts will correct. For the same reason the weighed rule can lose more than the rule of Section~\ref{sec:model} on the same tree. It is safe against routing without news and against all single plans, not against every rule. Examples of both are in the script \texttt{check\_weighing.py}.

\section{Growing circles}\label{sec:circles}

Which regions are best? We answer this for closures of single roads, one at a time, and the answer is a rule without regions. Let $D$ be the largest number of hops between two nodes, plus one. A road $z$ is open with its full capacity or closed with $R_z=0$; it stays closed for at least $D$ rounds, and after it has opened at least $D$ rounds pass until the next closure. Let $X$ be a best flow with all roads open, and $Y_z$ one with $z$ closed. A region takes the restriction of $X$ if its news says that all roads are open, and that of $Y_z$ if its news says that $z$ is closed, whenever this is among its best flows.

For a set $I$ of roads with $z\in I$ let $\sigma_z(I)$ be the excess, with $z$ closed, of the best flow that agrees with $X$ outside $I$ and has the border plan of $X$ on $I$. Let $\tau_z(I)$ be the excess, with $z$ open, of the best flow that agrees with $Y_z$ outside $I$ and has the border plan of $Y_z$ on $I$. Among several best flows a fixed one is used, and for the set of all roads this is $Y_z$ for $\sigma_z$ and $X$ for $\tau_z$. Put $\varphi_z=\sigma_z+\tau_z$. Larger sets have more choice, so $\varphi_z(I)\le\varphi_z(J)$ for $J\subset I$. The \emph{circle} $B_z(t)$ holds $z$ and all roads with both ends at most $t$ hops from the start of $z$.

\paragraph{Rule of growing circles.}
A node that knows that $z$ closed $t$ rounds ago, and that lies in $B_z(t)$, uses the flow that defines $\sigma_z(B_z(t))$. If $z$ opened $t$ rounds ago, it uses the one that defines $\tau_z(B_z(t))$. All other nodes go on as before. A node at most $t$ hops from the start of $z$ knows by then when $z$ has changed, so for $t\ge1$ all nodes of the circle agree. In round 0 nothing changes, since the only flow on $z$ alone with the given border plan is the old one. The only news is which road changed, and when.

The \emph{loss} $L_z$ of a rule is the total excess of its planned flows for one closing and one opening of $z$.

\begin{theorem}[Circles and trees]\label{thm:circles}
\leavevmode
\begin{enumerate}
\item The growing circles have $L_z=\sum_{t\ge0}\varphi_z(B_z(t))$. The rule of nested regions has at least this loss for every road $z$ and every tree of regions, and at least this planned excess in every single round.
\item On every network there is a random tree of regions whose expected loss is, for all roads $z$ at the same time, at most $\frac{16}{\ln2}(1+\ln n)$ times that of the growing circles. So for given frequencies of the closures some fixed tree has a mean loss within this factor of the circles, and so of the best tree.
\item On the street grid with $m\times m$ nodes below, $m\ge74$ and $\Lam\ge8$, if each road that is not on the rim is equally likely to close, every tree of regions has a mean loss of at least $1+\frac{\ln(m/27)-1}{72}$ times that of the growing circles.
\end{enumerate}
\end{theorem}

\noindent\emph{Street grid.} Neighbouring nodes are joined by one road in each direction, each with cost 1 and capacity $3/2$. For each road $(u,u')$ there is a demand of 1 from $u$ to $u'$. If $z=(u,u')$ is closed, the best is to send $1/2$ around each of the two blocks beside $z$.

A tree of regions has borders, and a closure near a border of high level has to wait for a large region even if the way around the block is short (Figure~\ref{fig:circles}). Part~3 says that no choice of borders avoids this. It is a statement about the order: its constant is not optimized, exceeds~1 from $m=74$ on, and reaches~2 only on grids far larger than any city. For the trees that we tried on the $32\times32$ grid, the numerical lower bound for the ratio was between $2.1$ (squares that are halved again and again) and $3.9$ (a random tree of part~2).

The comparison is between planned flows. A real flow can cost less if plans of different age leave a circulation that no demand feeds, and then a tree can really lose less than the circles. The comparison is also with trees, not with every rule: a junction close to $z$ that sends traffic on a long detour can react before the whole detour is inside the circle.

\section{Against every rule}\label{sec:every}

The circles were compared with trees of regions. Is there a rule that can stand against every rule with news of the same age? The answer depends on what vehicles carry with them, and on how many roads change. From here on the capacities before round 0 are known to all nodes, but a change in round 0 is news like any other.

Before round 0 nothing has changed for $D$ rounds, and the vehicles use fixed routes, with the flow $x_P$ on route $P$. Then road $z$ changes its capacity in round 0, to any value, and nothing else changes for at least $D$ rounds. Let $N_z(t)$ be the set of nodes at most $t$ hops from the start of $z$; they know $z$, its new capacity and the round of the change. The routes $x$ are known to all nodes. The \emph{loss} of a rule is here the sum of its excess over the rounds from round 0 on, for this change alone. The growing circles are used for any new capacity in the same way as for a closure.

\paragraph{Rules with routes.}
Every vehicle carries its whole route, including the part behind it and a mark if a node has changed it. A node may replace the rest of the route of a vehicle that passes it. What it does depends on its news of the capacities, on the route the vehicle carries and on random bits. A node whose news shows no change leaves the routes alone. Two rules \emph{start from the same routes} if their $x$ is the same.

\paragraph{Rules with signposts.}
A node divides the flow by destination only. The division depends on its news of the capacities and on random bits, but not on the route or the origin of a vehicle, nor on the flow that arrives. A node also has a division for destinations to which it sends nothing at present. This class is narrower than that of all rules in Section~\ref{sec:model}.

\paragraph{Rule of the first informed node.}
Let $K_z(t)$ be the set of all flows that arise if every vehicle follows its route in $x$ up to the first node of $N_z(t)$ and takes any way to its destination from there. In round $t$ the nodes of $N_z(t)$ choose a flow of $K_z(t)$ with the least cost for the new capacities, with a fixed choice among equals. The first of them that a vehicle meets gives it its new route, and the others leave it.

\begin{theorem}[Against every rule]\label{thm:every}
\leavevmode
\begin{enumerate}
\item In every round, for every road $z$ and every new capacity, the rule of the first informed node has at most the excess of every rule with routes that starts from the same routes, also of a randomized one and of one made for this very change. If the flow $F$ of $x$ is a best flow, and the circles and the regions start from this $F$, it also has at most the planned excess of the growing circles and of every tree of regions.
\item Let the state without news have weight $w_0>0$ and round $t$ after change $i$ weight $w_i\ge0$, for finitely many possible changes $i$ and $t<D$, the same at all times. The routes $x$ for which the rule of part 1 has the least weighted mean cost are the solution of a linear program. With them it is the best of all rules with routes.
\item For every $N\ge1$ and $\Lam>0$ there is a network with two roads such that for each of them alone some rule with signposts has no loss when it closes, while every rule with signposts has a mean loss of at least $N\Lam/2$ for one of them. The rule of part 1 has no loss for either, if the vehicles use these roads before.
\item For every $N\ge1$ and $\Lam>0$ there are a network and two cases of two closures in one round such that in each case some rule with routes has no loss, while every rule, with routes or with signposts, has a mean loss of at least $N\Lam/2$ in one of the cases.
\item For a network with some roads that may close let $V_j$ be the least worst mean loss that a rule can have if in round 0 at most $j$ of them close. For every $m\ge3$ and $C<m-1$ there is a network on which every rule has a mean loss of more than $C\,V_1$ for some single closure, or of more than $C\,V_m$ if all $m$ roads close. This holds for all rules of Section~\ref{sec:model} and for all rules with routes.
\end{enumerate}
\end{theorem}

For one change at a time the rule of part~1 is best for all roads at once, since everybody who acts knows the same, and those who know nothing do not disturb. With signposts a node that has not heard of the closure would need different signposts for different closures. With two closures the first node knows of one and has to guess the other. By part~5 this is not only a matter of lucky guesses: a rule that is good for single closures sends everybody to the same spare road, which is bad if many roads are closed. So a comparison with the best rule for several changes needs a known list of cases, or a smaller class of rules as in Theorem~\ref{thm:merged}.

\paragraph{A known list of cases.}
Suppose that the possible cases are known, for example all closures of at most $j$ roads, and that every vehicle carries the news of the nodes it has passed. If no vehicle visits a node twice, a rule with the least worst mean loss is the solution of a linear program, and probabilities of the cases prove that no other rule of this kind is better (Theorem~\ref{thm:known} in the appendix). In the network of the proof of Theorem~\ref{thm:every}, part~5, with $m=2$, $N=4$ and $T=10$ rounds, the least worst loss is $1.5$ for at most one closure and $4.6$ for at most two. A rule that waits for news loses 2 for one closure. The best rule sends half of each demand over the shared way in round 0, before anything is known.

\section{Several changes, and queues}\label{sec:ext}

\subsection{Changes in different rounds}

Now roads change in any rounds, one road per change, and a road can change more than once. Changes that are at least $D$ rounds old are known to all nodes, and before round 0 all nodes know the capacities. In round $k$ let $S$ be the capacities after all these changes, $F$ the best flow for $S$ with fixed routes, and $1,\dots,q$ the later changes, of sizes $|\Delta_i|$. In the state $S+i$ only the road of change $i$ has the value that this change gave it. Let $G_i$ be the flow of the rule of the first informed node in the state $S+i$, with the age of change $i$, and $e_i$ its excess there. To \emph{wait} means to use $F$, that is, to act on a change only when it is known everywhere. The \emph{loss} is the sum of the excess over all rounds. In this section $\Var$ is $\Lam$ times the sum of $|\Delta_i|$ over all changes, those of round 0 included.

\paragraph{Rule of shares.}
Let at most $m$ changes fall into any $D$ rounds in a row, with $m$ known. For each route of $F$, the first node on it that knows change $i$ takes $1/m$ of the vehicles that $F$ sends on this route, among those whose route has not been changed yet, and gives them the routes of $G_i$. All others go on. A node that knows several changes does this for each of them.

\begin{theorem}[Changes in different rounds]\label{thm:rounds}
\leavevmode
\begin{enumerate}
\item For every $L\ge3$, $N\ge1$, $\Lam>0$ and $0\le s<N$ there are a network and two roads with the following property. Take any rule that has no excess whenever only one of the two roads closes, in whatever round, like that of the first informed node. If one road closes in round 0 and the other in round $s$, this rule has an excess of at least $(L-1)\Lam$ in each of the rounds $s,\dots,N-1$, while waiting has an excess of $\Lam$, for a suitable choice of $F$ among the best flows.
\item In every round the rule of shares has an excess of at most
\[\frac1m\sum_{i=1}^q e_i+\Bigl(1-\frac1m\Bigr)\Lam\sum_{i=1}^q|\Delta_i|,\]
and this is at most $\Lam\sum_{i=1}^q|\Delta_i|$ if the changes are on different roads. In all cases its total loss is at most $D\cdot\Var$, a bound that waiting has as well. For a change with no other one within $D$ rounds its excess is at most $1/m$ times that of the first informed node plus $1-1/m$ times that of waiting.
\item For every $m\ge2$, $L\ge2$, $N\ge1$ and $\Lam>0$ there is a network with $m$ roads such that the following holds for every rule, also a randomized one and one that learns from flows. Count only the first $N$ rounds. If all $m$ roads close in round 0, waiting loses $N\Lam$, for a suitable choice of $F$; let the rule lose at most $C$ times as much in the mean. Then for one of the roads it loses at least
\[N\Lam\Bigl(1-\frac1m\Bigl(1+\frac{C}{L-1}\Bigr)\Bigr)\]
in the mean if only this road closes, while waiting loses $N\Lam$ and the first informed node nothing.
\end{enumerate}
\end{theorem}

The danger is a spare way that several detours share: each junction sends its traffic there and does not know of the others. This leaves a choice. The theorem suggests to act fully if changes at the same time are rare or use different spare ways, and to share if they compete for the same one. That a smaller part of informed drivers can lower the cost is known from models of route choice~\cite{LAS,Krall}.

\subsection{Merged circles}

Let the capacities of $m$ roads change in round 0, to any values, and then nothing change for at least $D$ rounds. All nodes know the old capacities, and before round 0 they use a best flow $F$ for them. A node $j$ hops from the start of a road learns its new capacity in round $j$. A region whose news shows the old capacities takes the restriction of $F$ whenever this is among its best flows for its plan. All choices among equals are fixed. The \emph{loss} of a rule is the sum of the excess of its planned flows over these rounds.

For $r\ge1$, two circles of radius $r$ around changed roads \emph{touch} if they have a node in common, and the \emph{groups} of radius $r$ are the unions of circles that are connected by touching. The \emph{wait} of a group $U$ of radius $r$ is the largest number of hops from a node of $U$ to the start of a road, changed or not, whose circle of radius $r$ has a node in common with $U$. The group is \emph{ready} in round $t$ if $t$ is at least its wait.

\paragraph{Rule of merged circles.}
Each node looks for the largest radius $r\le D$ for which it lies in a ready group. The nodes of this group replace $F$ on the roads of the group by a best flow for the new capacities with the border plan of $F$. Nodes in no ready group keep to $F$.

\smallskip
A rule is \emph{local} if its planned flow is $F$ in round 0, and in round $t\ge1$ a flow for the demand that agrees with $F$, for each destination, on all roads outside the circles of radius $t$ around the changed roads. Every tree of regions gives a local rule.

\needspace{5\baselineskip}
\begin{theorem}[Merged circles]\label{thm:merged}
\leavevmode
\begin{enumerate}
\item Each node finds its group from the news it has, all nodes of a group find the same one, and groups used in the same round have no node in common. The wait of a group with $s$ changed roads is at most $(2s+1)r$. The only messages are the changes, each passed on once over every road in each direction.
\item In every round $t\ge(2m+1)t'$ the excess of the merged circles is at most that of every local rule in round $t'\ge0$. So their loss is at most $2m+1$ times that of every local rule. If the local rule has no excess from a round $r\ge1$ on, $m$ can be replaced by the largest number of changed roads in one group of radius $r$.
\item For every odd $N\ge5$ and $\Lam>2$ there are a network and two cases of $m=N+1$ closures with the following property. For every rule, also a randomized one, the mean excess in one of the cases, summed over the rounds $2,\dots,(N-1)/2$, is at least $(N-3)(\Lam-2)/4$, while in each case some tree of regions has no excess in these rounds. The merged circles lose at least $m-1/2$ times as much as this tree.
\end{enumerate}
\end{theorem}

The factor pays for the wait until everybody in a group knows the whole group. By part~3 it is right up to a constant for this rule, and where circles touch no rule can be as good as every tree in every single round. The script \texttt{check\_merged.py} has many small networks on which a tree loses less than the merged circles. The rule is not defined for changes that fall in different rounds.

\subsection{News faster than vehicles}\label{sec:fast}

So far vehicles cross the network within a round, so news is slow. Now time is continuous and each vehicle is looked at alone, on two-way roads whose driving times do not depend on the traffic. Road $a$ takes the time $T_a$ in each direction, and news crosses it in the time $\kappa T_a$, with $\kappa>0$ the same for all roads, also if the road is closed. Nodes pass news on at once. Roads close and open again, both directions together, a finite number of times; a vehicle on a road that closes drives on to its end, and the open roads always connect the network. Both ends of a road see its state. A vehicle turns and learns only at nodes. Let $\ell$ be the longest $T_a$. Each node sends a vehicle along a shortest way for the states it knows, with a fixed choice among equals; if there is none, the vehicle waits. If $\kappa>1$, vehicles carry notes with all news of the nodes they have visited.

A vehicle starts at a node that has the news of all changes so far, with least time $\Phi_0$ to its destination. If change $i$ happens on its way, let $J_i$ be the jump of the least time from where it is, and $y_i$ its distance to the changed road, with all roads open. From a change on, the vehicle is \emph{not up to date} until it is next at a node that has the news of all changes so far.

\begin{theorem}[News faster than vehicles]\label{thm:fast}
\leavevmode
\begin{enumerate}
\item If $\kappa\le1$, a node knows all that the nodes a vehicle there has visited knew at that time, so notes change nothing. For every $\kappa>1$ there is a network on which the rule without notes sends a vehicle back to a closed road.
\item The travel time is at most $\Phi_0+\sum_iJ_i+2U$, with $U$ the total time in which the vehicle is not up to date. If $\kappa<1$, then $U\le\sum_i(\kappa y_i/(1-\kappa)+\ell)$.
\item If a road closes ahead while the vehicle is at a node, with a drive of length $d$ along the way of the vehicle left to it, and there is no other change, the vehicle loses at most $2\min(d,\kappa d/(1+\kappa)+\ell)$ against news without delay.
\item For every $N\ge1$ and $\kappa>0$ there is a network with roads of length 1 and a closure at distance $N$ such that every rule that loses nothing if no road closes loses at least $2\lceil\kappa N/(1+\kappa)\rceil$. There is also a network with two such roads on which, wherever a centre is placed, a vehicle loses at least $2N$ for one of the two closures, if nodes act only on its instructions and on the state of their own roads and nothing is lost without a closure.
\end{enumerate}
\end{theorem}

The vehicle and the news move towards each other. If a message needs 10 seconds for a road and a vehicle one minute, $\kappa=1/6$, and a vehicle drives a seventh of the way in vain, and at most one road more. So with fast messages and short roads the age of the news costs little per change. The theorem does not say how to divide traffic between the ways that are left, since there are no queues and no capacities in it. For several changes the sum in part~2 depends on the way the vehicle takes, so it is not a comparison with news without delay. A traveller that finds closed roads only by driving there is studied in~\cite{CTP}, and travellers that tell each other at once in~\cite{CTPcom}.

\subsection{Queues that block the road behind them}

In the earlier sections nobody was held up. Now time is again continuous, but roads fill up, and each road follows the simplified kinematic wave model~\cite{Newell}. Free traffic moves one road per time unit, at most $K$ vehicles fit on a road, and a jam dissolves from its head with a wave that moves backwards at $w>0$ roads per time unit; the capacity is $q=Kw/(1+w)$. Consider a stretch of $d$ roads from a junction $s$ to the start $z$ of a closing road. Let $E(t)$ and $L(t)$ be the numbers of vehicles that have entered and left the stretch, counted so that $L(t)=E(t-d)$ in free flow. Then $L(t)\le E(t-d)$ and
\begin{equation}\label{eq:storage}
E(t)\le L(t-d/w)+Kd .
\end{equation}
The junction is \emph{blocked} when more wants to enter than~\eqref{eq:storage} allows. The flow $x\le q$ wants to go over $z$, which lets through $R(t)\le x$. News of $R$ travels $v$ roads per time unit. At $s$ traffic can turn off into a detour with enough room, and vehicles pass $s$ in the order in which they arrive. Before time 0 all is free and $R=x$. If $R$ falls from $x$ to $c<x$ and nobody turns off, the tail of the queue moves backwards at
\begin{equation}\label{eq:tail}
u=\frac{x-c}{K-x-c/w}\le w .
\end{equation}

\begin{theorem}[News against queues]\label{thm:queue}
\leavevmode
\begin{enumerate}
\item Let $s$ let through $R(t-d/v)$ towards $z$ and turn off the rest. If $v\ge w$, $s$ is never blocked, for every $d$ and every sequence $R$ with values in $[0,x]$. If $v<w$ and $R$ falls once from $x$ to $c$, $s$ is blocked if and only if $u>v$, whatever $d$ is.
\item Take junctions and detours placed as in nested detours, with $0<d_1<\dots<d_m$ and room for $b_i>0$ on the detour of $s_i$. Let $R$ fall once from $x$ to $c=x-\sum_ib_i\ge0$, and let $s_i$ turn off $b_i$ from time $d_i/v$ on. No junction is ever blocked if and only if
\begin{equation}\label{eq:share}
\sum_ib_i\Bigl(\frac{d_i}{v}+d_i-d_1\Bigr)\le\frac{d_1}{u}\sum_ib_i .
\end{equation}
\item Let other traffic with constant flow $y>0$, $x+y\le q$, pass $s$ without entering the stretch. If $R$ falls once from $x$ to $c$ and $s$ changes its split only at a time $T>d/u$, the other traffic loses at least $\frac y2\bigl(1-\frac cx\bigr)\bigl(T-\frac du\bigr)^2$ of waiting time, and nothing with the junction of part~1 if $v\ge u$. For a centre $\ell_z$ roads from $z$ and $\ell_s$ roads from $s$, $T=(\ell_z+\ell_s)/v$.
\end{enumerate}
\end{theorem}

For one fall of $R$, part~1 with $v\ge w$ follows from the known fact that no wave in this model moves backwards faster than $w$. If several junctions share the traffic, the road behind the nearest one has to hold the queue until the gap made by the furthest one arrives, and this can fail even for fast news. The waiting time of the traffic to $z$ itself is not compared.

\section{Simulation on two road networks}\label{sec:sim}

We simulated the rules on the road network of Sioux Falls with the usual test demand (24 nodes, 76 roads, largest distance 6 hops). The flow model is that of Section~\ref{sec:model}. The demand is scaled such that the best flow without closures just fills the busiest roads, and $\Lam$ is twice the mean trip cost. The questions and the thresholds were fixed before the runs. \emph{Fixed areas} are six areas of equal size under the whole network, each planning with news as old as the area is large. \emph{One centre} sits at the node with the smallest mean way to all roads, and vehicles keep the newest plan of the junctions they have met. The size of the areas and of the smallest regions was chosen on separate random closures.

\begin{table}[ht]
\centering
\caption{Mean total loss on Sioux Falls relative to fixed areas ($=100$), for roads that close in one round and open in one round. One closure: each of the 76 roads. Two, five and ten closures: 10 random sets each.}
\label{tab:sf}
\begin{tabular}{lrrrr}
\hline
 & 1 road & 2 roads & 5 roads & 10 roads\\
\hline
First informed node & 25 & 27 & 33 & not run\\
Growing or merged circles & 52 & 106 & 107 & 106\\
One centre & 68 & 179 & 148 & 108\\
Nested regions & 105 & 107 & 107 & 106\\
Fixed areas & 100 & 100 & 100 & 100\\
\hline
\end{tabular}
\end{table}

\emph{First informed node.} For several closures vehicles carry the news of the nodes they have passed, and each new route is the best one for the closures known to the vehicle. This rule lost less than fixed areas and than the centre in all 20 sets of two or five roads. With 30 pairs of roads that close in different rounds and stay closed, it lost 20\% of what waiting loses, against 44\% for the centre and 59\% for the rule of shares with $m=2$. So the bad case of Theorem~\ref{thm:rounds} did not show on this map.

\emph{Circles.} Growing circles lost less than fixed areas for each road whose closure costs anything, but less than the centre for only 56 of these 75 roads; the threshold was 80\%. Merged circles lost about 6\% more than fixed areas, which is significant for five and ten roads.

\emph{Regions.} The map is so small that the best tree has no regions below the whole network, and nested regions are then one plan for all. For closures at random times, with 2\% of the roads closed on average, their loss differed from that of fixed areas by at most 3.3\%. In the same runs, for closures that last a quarter of the largest distance, waiting without any reaction lost half as much as every rule that follows its news without weighing it. The weighed rules of Theorem~\ref{thm:weigh} removed this harm.

These are results for one small map, without queues, and each node solves flow problems for the whole network.

\begin{center}
\fbox{\parbox{0.86\linewidth}{\centering\vspace{4mm}[Results on the road network of Anaheim.]\vspace{4mm}}}
\end{center}

\section{Limits}\label{sec:limits}

The model isolates the age of the news, and its limits follow from that. Demand is constant and known. Except in Theorems~\ref{thm:queue} and~\ref{thm:fast}, flow crosses the network within a round and overload costs a price instead of time. All drivers follow the plan. Every node knows the map and the demand and can solve flow problems of the size of its region or circle.

The bounds of Theorem~\ref{thm:regions} hold for every sequence and can be far above the least possible loss. For the rule of Section~\ref{sec:model}, that regions lose less than a single plan is shown for nested detours only, under the condition given after Theorem~\ref{thm:regions}. Theorem~\ref{thm:centre} is for one family of networks and does not say that regions are better than a centre on others. Theorem~\ref{thm:weigh} is about means and needs the law of the changes. Theorem~\ref{thm:circles} is for closures one at a time. Part~1 of Theorem~\ref{thm:every} needs one change at a time and the same routes before it, and junctions that learn of changes from news and not from the vehicles that pass. After a change two rules can hold different routes that are equally good, and then the comparison does not carry over to the next change. The linear program of part~2 can be large, and the return to the old capacities is not in its mean. The rule of shares in Theorem~\ref{thm:rounds} needs the number $m$, it can lose more than waiting on a given sequence, for example if a road closes and soon opens again, and part~3 is for one network, one of its roads and the first $N$ rounds. Theorem~\ref{thm:known} needs a finite list of cases and a fixed number of rounds, its rules do not learn from the flow that arrives, and its programs can be large. Theorem~\ref{thm:merged} is for changes in one round. Theorem~\ref{thm:fast} is for single vehicles on two-way roads, and its part~4 is for special networks. Theorems~\ref{thm:circles} and~\ref{thm:merged} are about planned flows. We do not know how hard it is to compute the best tree of regions, nor whether some local rule avoids a factor that grows with the number of changes in a group.

\section*{Scripts}
The scripts that check the statements numerically are at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/nested-detours-late-news/sim}. They compare the formulas with a simulation of the rules round by round on small networks. The proofs are on paper and are not formalized.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The model used for this paper is Claude Opus 5.6 (Anthropic). The author chose the problems and the checking rules, reviewed the claims, and is responsible for the content. The scripts that check parts of the results are in the repository named above.

\appendix
\input{proofs}

\end{document}

%% file: fig/circles.tex
\begin{tikzpicture}[scale=0.62,every node/.style={font=\footnotesize}]
\begin{scope}
\fill[blue!7] (-0.4,-0.4) rectangle (2.5,5.4); \fill[orange!12] (2.5,-0.4) rectangle (5.4,5.4);
\draw[gray!70] (0,0) grid (5,5);
\draw[line width=1.6pt] (2.5,-0.4)--(2.5,5.4);
\draw[dashed] (-0.4,2.5)--(5.4,2.5);
\draw[line width=1.2pt,red!75!black] (2,3)--(3,3) (2.38,2.84)--(2.62,3.16) (2.38,3.16)--(2.62,2.84);
\foreach \x in {0,...,5}\foreach \y in {0,...,5}\fill (\x,\y) circle (1.7pt);
\node at (2.5,-1.1) {(a) nested regions};
\end{scope}
\begin{scope}[xshift=8.2cm]
\filldraw[fill=green!10,draw=green!45!black] (-0.35,3)--(2,5.35)--(4.35,3)--(2,0.65)--cycle;
\filldraw[fill=green!24,draw=green!45!black] (0.65,3)--(2,4.35)--(3.35,3)--(2,1.65)--cycle;
\draw[gray!70] (0,0) grid (5,5);
\draw[line width=1.2pt,red!75!black] (2,3)--(3,3) (2.38,2.84)--(2.62,3.16) (2.38,3.16)--(2.62,2.84);
\draw[-{Latex[length=2mm]},line width=1pt,blue!70!black] (2,3)--(2,4)--(3,4)--(3,3.08);
\draw[-{Latex[length=2mm]},line width=1pt,blue!70!black] (2,3)--(2,2)--(3,2)--(3,2.92);
\foreach \x in {0,...,5}\foreach \y in {0,...,5}\fill (\x,\y) circle (1.7pt);
\node at (2.5,-1.1) {(b) growing circles};
\end{scope}
\end{tikzpicture}

%% file: fig/nested.tex
\begin{tikzpicture}[x=1.7cm,y=1cm,n/.style={circle,fill,inner sep=1.4pt},e/.style={-{Latex[length=2mm]}},every node/.style={font=\footnotesize}]
\node[n,label=below:$s_2$] (a) at (0,0) {}; \node[n] (b) at (1,0) {}; \node[n,label=below:$s_1$] (c) at (2,0) {}; \node[n] (d) at (3,0) {}; \node[n,label=right:$t$] (t) at (4,0) {};
\draw[e] (a)--(b); \draw[e] (b)--(c); \draw[e] (c)--(d); \draw[e,red!75!black,line width=1pt] (d)--node[below]{$z$}(t);
\node[n] (p) at (3,0.8) {}; \draw[e] (c)--(p); \draw[e] (p)--node[above,pos=0.35]{$B_1$}(t);
\node[n] (q1) at (1,1.7) {}; \node[n] (q2) at (2,1.7) {}; \node[n] (q3) at (3,1.7) {}; \draw[e] (a)--(q1); \draw[e] (q1)--node[above]{$B_2$}(q2); \draw[e] (q2)--(q3); \draw[e] (q3)--(t);
\end{tikzpicture}

%% file: proofs.tex
\section{Proofs for regions and one centre}

\begin{proof}[Proof of Theorem~\ref{thm:regions}, parts 1 and 2]
Fix $k$ and let $R=R(k)$. Let $g_J$ be the value of~\eqref{eq:cost} of the planned flow on $J$. For a region $I$ with plan $\beta_I$ and planned children $\beta_J$,
\[
g_I-f_I(\beta_I;R)=\sum_J\bigl(g_J-f_J(\beta_J;R)\bigr)+\Bigl[\sum_Jf_J(\beta_J;R)-f_I(\beta_I;R)\Bigr].
\]
For a single road $g_J=f_J$. The flow chosen for $I$ is best for $R'=R(k-A_I)$, so $\sum_Jf_J(\beta_J;R')=f_I(\beta_I;R')$. As costs are positive, best flows have no directed cycle for any destination, so the plans $\beta_J$ are possible ones. Let $\beta^\circ_J$ be the plans of the children in a flow on $I$ with plan $\beta_I$ that is best for $R$. They are possible too, and $f_I(\beta_I;R)=\sum_Jf_J(\beta^\circ_J;R)$, $f_I(\beta_I;R')\le\sum_Jf_J(\beta^\circ_J;R')$. So the bracket is at most
\[
\sum_J\Bigl(\bigl[f_J(\beta_J;R)-f_J(\beta_J;R')\bigr]-\bigl[f_J(\beta^\circ_J;R)-f_J(\beta^\circ_J;R')\bigr]\Bigr)\le\sum_J\sum_{i=0}^{A_I-1}\osc_J(k-i).
\]
Unrolled from the root, where $f$ is the least cost of the round, the excess of the planned flow is the sum of the brackets, and that of the real flow is not larger. Summed over $k$ each $\osc_J$ counts at most $A_I$ times, which gives~\eqref{eq:regions}.

For a fixed flow, the change of $R_a$ changes $\Lam\pos{F_a-R_a}$ by a number in an interval of length $\Lam|R_a(k)-R_a(k-1)|$ that does not depend on the flow, with ends $0$ and $\Lam(R_a(k-1)-R_a(k))$. The least value over all flows with plan $\beta$ then changes by a number in the sum of these intervals, which bounds $\osc_J(k)$.

For part 2, a road $a$ lies in children of the regions $I_0\supset I_1\supset\dots$ that contain it, and the ages at least halve from one to the next. So its change counts at most $A_{I_0}(1+\frac12+\frac14+\dots)\le2A_{I_0}$ times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:regions}, parts 3 and 4]
\emph{Distances.} A way from the start of $z$ to $s_i$ that uses $z$ must return along some $B_j$, which has $d_j+1$ roads. It reaches $s_j$ after more than $d_j$ hops, so it is never shorter than the main route, and $s_i$ is $d_i$ hops from the start of $z$.

\emph{Flow as news.} Flow crosses the network within a round, so a node on a detour or behind $z$ can see from its flow that a node $s_j$ has reacted, but not before round $d_j$ after the throw. From $t$ back to $s_i$ there are at least $d_i+1$ hops, and from a node of $B_j$, $j<i$, at least $d_i-d_j$. So this way too brings the news to $s_i$ not before round $d_i$. In round $\theta=0,\dots,d_m-1$ after a throw let $U$ be the set of all $i$ with $\theta<d_i$. The nodes $s_i$, $i\in U$, do not know the new $S$.

\emph{Excess.} Let $x_i$ be the flow into $B_i$, so $W-\sum_ix_i$ goes over $z$. If $S=1$ the best is $x=0$, and the excess is at least $\sum_ie_ix_i$. If $S=0$ the best is $x_i=b_i$, as $e_i<\Lam$ and $\sum_ib_i=W$. The overload is at least $W-\sum_ix_i=\sum_i(b_i-x_i)$ on $z$ and $x_i-b_i$ on $B_i$, so the excess is at least
\[
\sum_ie_i(x_i-b_i)+\Lam\pos{\textstyle\sum_i(b_i-x_i)}+\Lam\sum_i\pos{x_i-b_i}\;\ge\;\sum_i(\Lam-e_i)\pos{b_i-x_i}.
\]

\emph{Every rule.} The flow that $s_i$ receives depends on nodes further from $z$, which do not know the new $S$ either if $i\in U$. So for $i\in U$ the flow $x_i$ does not depend on the new $S$, and the mean of the two cases is at least
\[
\tfrac12\sum_{i\in U}\bigl(e_ix_i+(\Lam-e_i)\pos{b_i-x_i}\bigr)\ge\tfrac12\sum_{i\in U}\min(e_i,\Lam-e_i)\,b_i\ge\tfrac\Lam8\sum_{i\in U}b_i .
\]
The index $i$ is in $U$ for $d_i$ rounds, which gives the lower bound of part 3.

\emph{Regions.} Any two nodes of $I_i$ lie on a common ring of at most $2d_i+2$ roads, made of two ways to $t$ from some $s_j$ with $j\le i$. So $A_{I_i}\le d_i+1$. The plan of $I_i$ fixes the flow into $B_i$ from the value of $S$ that is $A_{I_i}$ rounds old. If that value is 1, nothing goes into $B_i$. If it is 0, $s_i$ sends $b_i$: no node before $s_i$ sends more than $b_j$ into its own detour, so at least $b_1+\dots+b_i$ reaches $s_i$; in the best division for $S=0$ all detours in $I_i$ are then full, since $e_j<\Lam$, and what is left costs $\Lam$ on $z$ but at least $\Lam+e_i$ more on $B_i$. So the excess is the sum of $e_ib_i$ over the $i$ with old value 0 if $S=1$, and of $(\Lam-e_i)b_i$ over the $i$ with old value 1 if $S=0$. In at most $\min(d_i+1,d_m)$ of the $d_m$ rounds after a throw the old value belongs to an earlier coin, which is independent of the new one. Then the mean for $i$ is $\frac14e_ib_i+\frac14(\Lam-e_i)b_i=\frac\Lam4b_i$. In the other rounds it is 0. This gives the upper bound, and $d_i+1\le2d_i$ gives the factor 4.

\emph{Part 4.} Take $m=1$, $d_1=d$, $b_1=W$, $e_1=\Lam/2$, with $z$ open at the start and coins thrown in the rounds $d,2d,\dots,Nd$. The bound for every rule with $\min(e_1,\Lam-e_1)=\Lam/2$ is $\frac\Lam4W$ per round, so $\frac{\Lam W}4d$ for each of the $N$ throws, on average over the coins and the rule. So some sequence of the coins has at least this mean over the rule alone. There are at most $N$ changes, each of $\Lam W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:centre}]
The excess is the sum over the $M$ networks, and each of them receives all of $W$ under every rule. In particular the root region has no choice, and by the proof above the regions have a mean of at most $\frac\Lam4hW$ per network and throw.

Let the centre be a node of network $j'$, let $j\ne j'$ and $\delta=|j-j'|$. The way from the start of $z$ in network $j$ to the centre and from there to $s_1$ of network $j$ has at least $(2\delta-1)h-1$ hops. Flows inside network $j$ depend only on the plans of the centre, and every network passes on all of $W$, so flows do not bring the news earlier. For so many rounds after a throw, or for all $Mh$, the split there does not depend on the new coin, and its mean excess is at least $\frac{\Lam W}4$ per round. So network $j$ has at least $\frac{\Lam W}4\bigl(h\min(M,2\delta-1)-1\bigr)$ per throw.

With $\Delta$ networks on one side of the centre and $M-1-\Delta$ on the other, the sum of $\min(M,2\delta-1)$ over one side is a convex function of $\Delta$, equal to $\Delta^2$ as long as $2\Delta-1\le M$. So the sum over both sides is least for the most even division, where neither side reaches the cap, and it is at least $(M-1)^2/2$. The centre has at least
\[
\frac{\Lam W}4\Bigl(\frac{h(M-1)^2}2-(M-1)\Bigr)\ge\frac{\Lam Wh}4\cdot\frac{(M-1)^2-(M-1)}2=\frac{\Lam Wh}4\cdot\frac{(M-1)(M-2)}2
\]
per throw, as $h\ge2$. Divided by $\frac{\Lam Wh}4M$ this is the claim. For $M=5$ it is $6/5$, and it increases with $M$.
\end{proof}

\section{Proof of Theorem~\ref{thm:weigh}}

\begin{proof}
\emph{Part 1.} The chain is reversible. Given the state $A$ rounds ago, $z$ is closed with probability $p+(1-p)r^A$ if it was closed then, and $p(1-r^A)$ if it was open. So ``closed then, open now'' and ``open then, closed now'' both have probability $p(1-p)(1-r^A)$. The first costs $e$ per unit when the news is followed, the second $\Lam-e$, together $\Lam$. A fixed routing over $z$ costs $\Lam-e$ with probability $p$. The one over the detour costs $e(1-p)$, which is more, as $p<e/\Lam$.

The weighed rule sends the flow over the detour if and only if the probability of a closure given the news is more than $e/\Lam$. After the news ``open'' this never happens. After ``closed'' it happens for $p+(1-p)r^A>e/\Lam$, that is for $A<A^*$. So the rule follows the news up to $A^*$ and ignores it afterwards. The inequality $\Lam(1-p)(1-r^A)>\Lam-e$ is the same as $(1-p)r^A<e/\Lam-p$, which gives the threshold. For $p\to0$ and $\ell\to\infty$, $\log(1/r)$ is $1/\ell$ to first order.

\emph{Part 3.} It is enough to divide one region $I$ with single roads as parts into regions $J$. Both rules find the same flow $X$ on $I$, from the same plan and the same news by the same choice. In the finer tree each $J$ then takes, among the flows with the plan that $X$ has on $J$, one with the least mean cost given $\mathcal S_J(k)$. The restriction of $X$ to $J$ is such a flow, and it is known to $J$, since $\mathcal S_J(k)$ contains $\mathcal S_I(k)$. So given $\mathcal S_J(k)$ the mean cost on $J$ is at most that of $X$. Take the mean and add over the parts $J$.

\emph{Part 2.} The least cost of a round does not depend on the rule, so rules can be compared by the mean of~\eqref{eq:cost}. A flow that depends only on $\mathcal S_{I_0}(k)$ has a conditional mean given $\mathcal S_{I_0}(k)$ that is a value of~\eqref{eq:weigh} for the root, and the single plan has the least one. A fixed routing is such a flow, and so is the real flow of a rule by which all nodes follow one plan computed from $\mathcal S_{I_0}(k)$. Every tree arises from the single plan by dividing regions, from the top down. So part 3 gives the claim for the planned flow of the weighed rule, and its real flow costs at most as much.
\end{proof}

\section{Proof of Theorem~\ref{thm:circles}}

\begin{proof}[Proof of part 1]
\emph{Circles.} In round $t$ after a change exactly the flows that define $\sigma_z$ and $\tau_z$ are planned, and after $D$ rounds the circle holds all roads.

\emph{Regions.} The regions that contain $z$ form a chain, and their ages do not decrease from the inside out. In round $t$ after the closure those with $A_I\le t$ know of it. Let $I$ be the largest of them, or $z$ alone if there is none. The regions above $I$ plan with all roads open and take the restriction of $X$, so $I$ has the border plan of $X$. Now $I$ and all its parts that contain $z$ plan with $z$ closed, and parts without $z$ have correct values. What they find together is a best flow on $I$ with this plan, so the excess is $\sigma_z(I)$. After $D$ rounds the root knows of the closure and $Y_z$ is planned. In round $t$ after the opening the regions above $I$ still plan with $z$ closed and take the restriction of $Y_z$ or a flow of equal cost, and the excess is $\tau_z(I)$ in the same way.

By definition of $A_I$, every node of $I$ is at most $A_I\le t$ hops from the start of $z$. So $I\subset B_z(t)$, and $\sigma_z$ and $\tau_z$ do not increase from $I$ to $B_z(t)$.
\end{proof}

\begin{proof}[Proof of part 2]
\emph{Tree.} Take a random order of the nodes and a random number $b\in[1,2)$ with density $1/(b\ln2)$. For $i=0,1,2,\dots$ put $\rho_i=b\,2^{i-1}$. Let all nodes be one cluster at the top level, the first one with $\rho_i\ge D$. On each level $i$ below it each cluster is divided: a node goes to the first node $w$ in the random order with $\hops(\text{node},w)\le\rho_i$. At level 0 all clusters are single nodes. A region holds the roads whose starts lie in one cluster; below level 0 come the single roads. Clusters without roads are dropped, and so are regions equal to the one above. Two nodes in a cluster of level $i$ are at most $2\rho_i<2^{i+1}$ hops apart, and the end of a road is one hop from its start. So the region has age at most $2^{i+1}$.

\emph{Cut circles.} Let $x$ be the start of $z$ and $t\ge1$. If all nodes at most $t$ hops from $x$ are in one cluster, its region contains $B_z(t)$. Look at a level $i$ on which they are not all assigned to the same $w$. Number all nodes $w_1,w_2,\dots$ by their distance from $x$, and let $w_j$ be the first node in the random order that is at most $\rho_i$ hops from one of the nodes at most $t$ hops from $x$. Then $w_j$ takes some of them and not all, so
\[
\hops(x,w_j)-t\le\rho_i<\hops(x,w_j)+t .
\]
The nodes $w_1,\dots,w_{j-1}$ are then also at most $\rho_i$ hops from one of these nodes, so $w_j$ comes first among $w_1,\dots,w_j$, which has probability $1/j$ for every $b$.

If $i$ is the highest level on which they are divided, they are in one cluster of level $i+1$, and a region with age at most $2^{i+2}\le8\rho_i$ contains $B_z(t)$. The numbers $\rho_i$ for different $i$ lie in disjoint intervals and have density $1/(\rho\ln2)$ there. So the expected age of the smallest region that contains $B_z(t)$ is at most
\[
\sum_i\E\bigl[8\rho_i\,\mathbf 1(\text{level }i\text{ divides})\bigr]\le\sum_{j=1}^n\frac1j\int8\rho\,\frac{d\rho}{\rho\ln2}\le\sum_{j=1}^n\frac1j\cdot\frac{16t}{\ln2}\le\frac{16}{\ln2}(1+\ln n)\,t,
\]
where for each $j$ the integral is over an interval of length at most $2t$.

\emph{Loss.} For $y>0$ let $T(y)$ be the first round $t$ with $\varphi_z(B_z(t))\le y$, and $T'(y)$ the first one in which the largest informed region $I$ has $\varphi_z(I)\le y$. The loss of the circles is $\int_0^\infty T(y)\,dy$, that of the regions $\int_0^\infty T'(y)\,dy$. If $T(y)=0$, then $T'(y)=0$, as both start with $z$ alone. Otherwise $T'(y)$ is at most the age of the smallest region that contains $B_z(T(y))$. So $\E T'(y)\le\frac{16}{\ln2}(1+\ln n)T(y)$, for all $z$ at the same time. Take the mean over $z$ with the given frequencies: some tree is at most as costly as the mean over the random trees, and by part 1 the circles are at most as costly as the best tree.
\end{proof}

\begin{proof}[Proof of part 3]
\emph{Circles.} The flow $X$ sends each demand over its own road, and $Y_z$ sends $1/2$ around each block beside $z$. They are the only best flows: every other way costs at least 2 more per unit, an overload costs $\Lam\ge8$, and only two ways of three roads avoid $z$, each with room for $1/2$. The two blocks lie in $B_z(2)$, so $\varphi_z(B_z(t))=0$ for $t\ge2$. For $t=0,1$ it is at most $\varphi_z(\{z\})=(\Lam+1-3)+(3-1)=\Lam$. So the circles lose at most $2\Lam$.

\emph{A road with too little room around it.} Let $z=(u,u')\in I$, and suppose that $I$ has at most one other road that leaves $u$, or at most one other that enters $u'$. In the first case the $\kappa+1\le2$ roads of $I$ that leave $u$, with $z$ among them, must carry at least $\kappa+1$ units by the border plan of $X$, and have capacity $3\kappa/2$ in total. So the overload is at least $1/2$. The second case is the same for the roads that enter $u'$. No flow with the border plan of $X$ costs less than $X$ on $I$, so $\sigma_z(I)\ge\Lam/2-2\ge\Lam/4$.

\emph{Counting.} Call $z$ \emph{good} at age $A\ge1$ if it lies in a region of age at most $A$ with at least three roads that leave $u$ and at least three that enter $u'$. The largest regions of age at most $A$ have no roads in common. For such a region $I$ let $T_I$ be the nodes with at least three leaving roads in $I$, and $H_I$ those with at least three entering ones. A node has at most four roads of each kind, so the sets $T_I$ are disjoint, and so are the $H_I$. All nodes of $I$ are at most $A$ hops from one node, so $|T_I|,|H_I|\le2A^2+2A+1\le5A^2$.

Good roads of $I$ lead from $T_I$ to $H_I$. In one row of the grid, the roads from nodes of $T_I$ to nodes of $H_I$ form a graph without cycles if each node is taken once as a start and once as an end. So a row that contains $\nu\ge1$ such starts and ends has at most $\nu-1$ of these roads, and the same holds for columns. Put $s_I=(|T_I|+|H_I|)/2$, and let $\rho$ rows and $\gamma$ columns contain nodes of $T_I$ or $H_I$. Then $\rho\gamma\ge s_I$, and $I$ has at most
\[
4s_I-\rho-\gamma\le4s_I-2\sqrt{s_I}\le\Bigl(4-\frac2{\sqrt5A}\Bigr)s_I
\]
good roads. As $\sum_Is_I\le m^2$, there are at most $(4-\frac2{\sqrt5A})m^2$ good roads in all. There are $4(m-1)(m-2)\ge4m^2-12m$ roads that are not on the rim. So at least the fraction $\frac1{2\sqrt5A}-\frac3m$ of them is not good, and this is at least $\frac1{4\sqrt5A}$ for $A\le m/(12\sqrt5)$.

\emph{Loss.} In round $t\ge2$ after its closure, a road that is not good at age $t$ has an excess of at least $\Lam/4$, while the circles have none any more. In the rounds before, the regions lose at least as much as the circles by part 1. So the mean loss of the regions is at least that of the circles plus
\[
\frac\Lam4\sum_{2\le t\le m/(12\sqrt5)}\frac1{4\sqrt5\,t}\ge\frac\Lam4\cdot\frac{\ln(m/(12\sqrt5))-1}{4\sqrt5},
\]
and the circles lose at most $2\Lam$. With $8\cdot4\sqrt5<72$ and $12\sqrt5<27$ this is the claim.
\end{proof}

\section{Proof of Theorem~\ref{thm:every}}

\begin{proof}
\emph{Part 1.} Let any rule with routes that starts from $x$ be given, and fix its random bits. Before a vehicle meets a node of $N_z(t)$, all nodes it passes have no news of a change and leave its route alone. So it follows its route in $x$ up to its first node of $N_z(t)$, and the flow of the rule lies in $K_z(t)$. The rule of the first informed node takes the best flow of $K_z(t)$. All nodes of $N_z(t)$ know $x$, $z$, the new capacity and $t$, so they find the same one, for every $z$ at the same time. The mean over random bits is not less than the least value.

Now let $G$ be the planned flow of the circles or of a tree in round $t$, and $F$ the flow of $x$, a best flow, which both start from. Where $G$ and $F$ differ for some destination, both ends of the road lie in $N_z(t)$. Let $u$ be the flow of the vehicles in $x$ up to their first node of $N_z(t)$, for each destination. It uses only roads that leave nodes outside $N_z(t)$, and there $u\le F=G$. So $G-u\ge0$, and it brings what arrives at the nodes of $N_z(t)$ to the destinations, up to circulations, which only cost more. So $G$ without these circulations lies in $K_z(t)$.

\emph{Part 2.} For fixed $z$ and $t$ the first informed node of each route is fixed. So the flow up to these nodes, and the amounts that arrive at each of them for each destination, are linear in $x$. The flow from there on is given by linear equations and signs, and the cost by one more variable per road for the overload. The weighted sum of the costs over all states, with $x$ common to all, is a linear program with one variable for each route. Finitely many routes are enough: if a route has a cycle in which every node was already visited before, the cycle can be left out. The first informed node stays the same in every state, and the flow only gets smaller. What is left has at most $n^2$ roads, since between the first visits of two new nodes no node has to repeat. Cycles that visit a new node have to be allowed, since a detour past a node with early news can pay. The value of the program is not more than the mean cost of any rule with routes: by part 1 for a rule with fixed $x$, and for $x$ that depend on random bits or on the round because a mean of such costs is not less than the least one.

\emph{Part 3.} All traffic goes to one node $b$, two units from $s_1$ and two from $s_2$. The road $z_i$ leads from $s_i$ to $w_i$. There are two roads $e=(q,h)$ and $e'=(q',h')$ of capacity 1, and a node $p$ with one road to $q$ and one to $q'$. Ways of $N$ roads lead from $s_1$ to $p$ and to $q'$, from $s_2$ to $p$ and to $q$, and from $w_1,w_2,h$ and $h'$ to $b$. The ways from $s_1$ and from $s_2$ to $p$ have capacity 1, all other roads capacity 4. All ways from $s_1$ to $b$ cost the same, and all ways from $s_2$ to $b$. So a flow without overload is best, and the excess is $\Lam$ times the overload.

The node $p$ is $N$ hops from $s_1$ and from $s_2$. Up to round $N-1$ it does not know of a closure, so the fraction $y$ of the flow that it sends to $q'$ does not depend on which road has closed. Let $z_1$ close, and let $f$, $a$ and $2-a-f$ be the flows that $s_1$ sends over $z_1$, to $p$ and to $q'$. The overload is at least $f$ on $z_1$, $\pos{a-1}$ on the way to $p$ and $\pos{1-a-f+ay}$ on $e'$. If $a\le1$, the sum is at least $1-a+ay\ge y$. If $a>1$, it is at least $a-1+(1-a+ay)=ay\ge y$. In the same way the overload is at least $1-y$ if $z_2$ closes. The two cases together have at least $\Lam$ in each of the rounds $0,\dots,N-1$, also in the mean over random bits, so one of them has a mean loss of at least $N\Lam/2$. With $y=0$ there is no loss if $z_1$ closes: $s_1$ sends one unit to $p$ and one to $q'$. With $y=1$ there is none if $z_2$ closes. With routes $s_1$ and $s_2$ know the closure in round 0 and choose the whole way, so the rule of part 1 has no loss in either case.

\emph{Part 4.} One unit goes from $a$ to $b$. A road $z$ leads from $a$ to $b$, and ways of $N$ roads lead from $a$ to $l$ and to $r$, and from $l'$ and $r'$ to $b$, with roads $(l,l')$ and $(r,r')$. All capacities are 1, and all ways from $a$ to $b$ cost the same. In one case $z$ and $(l,l')$ close, in the other $z$ and $(r,r')$. The node $a$ is $N$ hops from $l$ and $r$. Up to round $N-1$ it knows only that $z$ is closed, so it divides its unit in the same way in both cases, and whatever it sends to $l$ has to use $(l,l')$. Let $f$, $u$ and $1-f-u$ be the flows over $z$, $l$ and $r$. The overload is $f+u$ in the first case and $1-u$ in the second, together at least 1. So one case has a mean loss of at least $N\Lam/2$. The rule that sends everything over $r$ when $z$ closes has no loss in the first case, the one that sends everything over $l$ none in the second.

\emph{Part 5.} Let $\Lam=3$; for other prices all costs can be scaled. From each of $m$ nodes $u_i$ one unit goes to $b$, and it has three ways. The own way leads over one road to $o_i$, then over a road that may close, and then over $N$ roads to $b$. The shared way leads over $N$ roads to $s$, over a road $(s,s')$ of capacity 1 for all together, and over $N$ roads to $b$. The private way has $N$ roads. All other capacities are $m$. The shared way costs 1 more than the own one, the private way 2 more. Nodes other than the $u_i$ have no choice. Every way from $u_i$ to $u_j$ for $i\ne j$ leads over $s$, $s'$ or $b$ and has at least $2N$ roads, and a change of the flow of $u_i$ can be seen at these nodes from round 1 on. So up to round $N$ the node $u_j$ knows nothing about the other roads, not even from flows. From round $2N+1$ on every $u_i$ knows all closures.

\emph{Upper bounds.} If only the road of $u_i$ closes, it can send its unit over the shared way from round 1 on. In round 0 the excess is $3-1$. So $V_1\le2$. For $V_m$ let each $u_i$ whose road is closed use the private way from round 1 to round $2N$, and all a best flow afterwards. If $j\ge1$ roads are closed, a best flow costs $1+2(j-1)$ more than all own ways. So the excess is $3j-(2j-1)=j+1$ in round 0 and 1 in each of the rounds 1 to $2N$, and $V_m\le m+1+2N$.

\emph{Every rule.} Suppose that a rule has a mean loss of at most $CV_1$ for every single closure and of at most $CV_m$ if all roads close. In a round from 1 to $N$ let $x_i$ be the mean flow that $u_i$ sends over the shared way if it knows only that its own road is closed. It is the same in both cases. If only the road of $u_i$ is closed, the mean excess is at least $1-x_i$, so the sum of $1-x_i$ over these rounds is at most $2C$. If all are closed, let $S$ be the flow over the shared way. The excess is at least
\[
S+2(m-S)+3\pos{S-1}-(2m-1)=1-S+3\pos{S-1}\ge2(S-1).
\]
The sum of the means over these rounds is at least $2((m-1)N-2Cm)$, and at most $C(m+1+2N)$. For $N\to\infty$ this gives $C\ge m-1$.
\end{proof}

\section{A known list of cases}

Let $T$ rounds and a finite list of cases be given, each a sequence of capacities, with the same capacities before round 0; for example all closures of at most $j$ roads in round 0. A node knows the list and the capacities before round 0 and has news as before, but does not know which case it is; unlike in Section~\ref{sec:model}, $R(0)$ is not known to all. Every vehicle carries a \emph{note} with its route so far and all news of the nodes it has passed. A \emph{rule with notes} fixes for each destination how the vehicles at a node are divided among the next roads. For each vehicle this may depend on the round, its own note, the news of the node and on random bits, but not on the flow that arrives or on the notes of others. Vehicles visit no node twice.

\begin{theorem}[Known cases]\label{thm:known}
Among all rules with notes, one with the least worst mean loss over the cases, and one with the least mean loss for given probabilities of the cases, are solutions of linear programs. The least worst mean loss is the largest least mean loss over all probabilities of the cases, so probabilities prove a lower bound for every rule with notes.
\end{theorem}

The reason is the note: a vehicle never knows less than at an earlier junction, so its choices form a tree, and flows add up without products of the choices of different nodes. Linear programs over sequences of choices are a known tool for games in which a player forgets nothing~\cite{Stengel}, and routing policies that depend on the news met on the way are known for single travellers~\cite{GC}. The programs can be large, since the number of routes can grow exponentially with the network.

\begin{proof}
Let $y(\pi,\nu)$ be the flow that takes the route $\pi$, for a destination and a round, if the notes at the nodes of $\pi$ before its last road are $\nu$. In a case $s$ the note at a node depends only on the route so far, the round and $s$, and not on what other vehicles do. So in case $s$ the flow on a road $a$ is the sum of $y(\pi,\nu_s(\pi))$ over the routes $\pi$ with last road $a$, which is linear in $y$. A rule with notes gives numbers $y\ge0$ such that at every node before the destination, for every note $\nu'$ that can occur there, the sum of $y(\pi a,\nu')$ over the next roads $a$ is $y(\pi,\nu)$, with $\nu$ the part of $\nu'$ before the last node, and the demand if $\pi$ is empty. The other way round such numbers give a rule: divide in the proportions $y(\pi a,\nu')/y(\pi,\nu)$, in any way if $y(\pi,\nu)=0$. With random bits, whether shared by several nodes or not, the means of the $y$ satisfy the same equations, and the loss of the means is in each case at most the mean loss, as the cost is convex.

The loss in case $s$ is the sum over rounds and roads of $c_aF_a+\Lam\pos{F_a-R^s_a}$, less a constant. With a variable for each overload, ``loss in case $s$ at most $v$ for all $s$'' is a set of linear inequalities, and the least $v$ is the solution of a linear program. For given probabilities the mean loss is linear in the same way. A solution exists, since the $y$ are bounded. With a fixed choice among equal solutions every node finds the same rule.

The set of all $y$ is convex and compact, the loss in each case is convex and continuous in $y$, and the mean over the cases is linear in the probabilities. So the least worst loss and the largest least mean loss are equal by the minimax theorem.
\end{proof}

\section{Proof of Theorem~\ref{thm:rounds}}

\begin{proof}
\emph{Parts 1 and 3, network.} From each of $m$ nodes $u_i$ one unit goes to $b$, with $m=2$ in part~1. The own way starts with a road $z_i$ of capacity 1 that may close, and goes on over $N$ roads. The shared way leads over $N$ roads to a node $a$, over $L$ roads of capacity 1 in a row, and over $N$ roads to $b$. All other capacities are $m$, and both ways cost the same. Of the best flows we choose the $F$ on the own ways. Two nodes $u_i$ and $u_j$ are at least $2N$ hops apart, and $a$ and $b$ are at least $N$ hops from each $u_j$. So $u_j$ hears nothing of a change at $u_i$ within $N$ rounds after it, not even from flows.

If only $z_i$ is closed, the excess is at least $\Lam(1-x_i)$, with $x_i$ the flow that $u_i$ sends over the shared way. If all are closed, let $X$ be the flow over the shared way. The overload is $m-X+L\pos{X-1}$, and at best $m-1$, with $X=1$. So the excess is $\Lam(1-X+L\pos{X-1})\ge(L-1)\Lam(X-1)$. Waiting means $X=0$ and an excess of $\Lam$.

\emph{Part 1.} The rule has to send $x_i=1$ when $u_i$ knows only of its own closure. From round $s$ on both roads are closed, and up to round $N-1$ neither node knows of the closure at the other. So $X=2$.

\emph{Part 3.} Let $x_i(t)$ be the mean of $x_i$ in round $t<N$ if $u_i$ knows only of its own closure. It is the same whether only $z_i$ has closed or all. So the sum over these rounds of $(L-1)\Lam(\sum_i x_i(t)-1)$ is at most $CN\Lam$. So for some $i$ the mean of $x_i(t)$ over the $N$ rounds is at most $(1+C/(L-1))/m$, and the loss when only $z_i$ closes is at least $N\Lam$ times 1 less this number.

\emph{Part 2, the rule can be carried out.} At most $m$ changes are not yet known to all. For a route of $F$ with flow $x$ each of them takes $x/m$, together at most $x$, so there are always enough vehicles whose route has not been changed. A node that knows change $i$ knows $S$ and the age of $i$, so it knows $G_i$ and its fixed division into new routes. Together the vehicles form the flow $\frac1m\sum_iG_i+(1-\frac qm)F$.

\emph{Part 2, excess.} Let $R$ be the present capacities. It differs from $S+i$ only by later changes of the same road and by changes of other roads. For a fixed flow the cost changes between $S+i$ and $R$ by a number in an interval of length at most $\Lam\sum_{j\ne i}|\Delta_j|$ that does not depend on the flow, and so does the least cost. So the excess of $G_i$ at $R$ is at most $e_i+\Lam\sum_{j\ne i}|\Delta_j|$, and that of $F$ at most $\Lam\sum_j|\Delta_j|$. The cost is convex, so the excess of the rule is at most
\[\frac1m\sum_i\Bigl(e_i+\Lam\sum_{j\ne i}|\Delta_j|\Bigr)+\Bigl(1-\frac qm\Bigr)\Lam\sum_j|\Delta_j|=\frac1m\sum_ie_i+\Bigl(1-\frac1m\Bigr)\Lam\sum_j|\Delta_j|.\]
By Theorem~\ref{thm:every} $e_i$ is at most the excess of $F$ at $S+i$, so at most $\Lam$ times the sum of $|\Delta_j|$ over the changes of this road up to change $i$. Only later changes of this road and changes of other roads separate $S+i$ from $R$, so no change counts twice, and the excess of $G_i$ at $R$ is at most $\Lam\sum_j|\Delta_j|$, like that of $F$, and by convexity that of the rule. Each change counts in at most $D$ rounds. If there is only one later change, the flow is $\frac1mG_1+(1-\frac1m)F$, and the last claim is the convexity of the cost.
\end{proof}

\section{Proof of Theorem~\ref{thm:merged}}

Trees of regions give local rules: a region that contains a changed road and has news of its change has age at most $t$, so it lies in the circle of radius $t$ around this road, and outside the largest such regions $F$ stays. In round 0 no region with more than one road has news.

\begin{proof}[Proof of part 1]
Let $v$ be a node of a ready group $U$. It has news of round 0 or later about every road whose circle would touch $U$. So it knows all changed roads of $U$, and it knows that there are no more. The other way round, let $v$ find a group from the changes it knows, with a wait of at most $t$. Then it would know every further changed road that belongs to the group, so the group is the true one. A group lies in one group of each larger radius, and different groups of the same radius have no node in common. So two ready groups are nested or have no node in common, and the largest ones that contain a node are the same for all their nodes.

The starts of two roads whose circles of radius $r$ touch are at most $2r$ hops apart. So in a group with $s$ changed roads a node is at most $r+2r(s-1)$ hops from the start of each of them, and at most $(2s+1)r$ hops from the start of any road whose circle touches the group. The wait is also less than $D$. So from round $D$ on all changes are in one ready group that holds all roads, and there is no excess.
\end{proof}

\begin{proof}[Proof of part 2]
Let $G$ be the flow of a local rule in round $t'$ and $t\ge(2m+1)t'$. For $t'=0$ we have $G=F$, and the merged circles are not worse than $F$ in any round, since $F$ is allowed in every group.

From round $D$ on there is no excess, so let $1\le t'<D$. The groups of radius $t'$ have at most $m$ changed roads, so all of them are ready, and each lies in a group $U$ that is used in round $t$. For each destination $G-F$ is 0 outside the groups of radius $t'$. These have no node in common, so $G-F$ has no net flow out of any node of a group, counted over the roads of the group alone. So $G$ has the border plan of $F$ on every $U$ that is used, and agrees with $F$ outside. On $U$ the merged circles have the least cost with this plan. Add over the groups.

Each $t'$ stands for the $2m+1$ rounds $t$ with $\lfloor t/(2m+1)\rfloor=t'$. For the last claim, the local rule has a best flow in round $r$, and so have the merged circles as soon as all groups of radius $r$ are ready. Before that only radii $t'\le r$ are used, and their groups have no more changed roads than those of radius $r$.
\end{proof}

\begin{proof}[Proof of part 3]
\emph{Network.} For $i=1,\dots,N$ there is a demand of 1 from $a_i$ to $b_i$ and a road $z_i$ from $a_i$ to $b_i$. For $i=0,\dots,N$ there is a spare road $q_i$ from $p_i$ to $p'_i$. Further roads lead from $a_i$ to $p_{i-1}$ and to $p_i$, and from $p'_{i-1}$ and from $p'_i$ to $b_i$. All costs and capacities are 1, and $F$ uses only the $z_i$. In both cases all $z_i$ close; in case A also $q_0$, in case B also $q_N$.

\emph{Trees.} In case A let the regions be $\{z_i,(a_i,p_i),q_i,(p'_i,b_i)\}$ for $i=1,\dots,N$, all other roads being single. Their age is 2. From round 2 on every demand goes over its own $q_i$, which is a best flow at cost 3 each. In case B take $q_{i-1}$ in place of $q_i$.

\emph{Every rule.} Let $i=(N+1)/2$, and let $a_i$ send $x$ to $p_i$, $y$ to $p_{i-1}$ and $w=1-x-y$ over $z_i$. In case A the demands $1,\dots,i-1$ and the flow $y$ can only use $z_1,\dots,z_{i-1}$ and $q_0,\dots,q_{i-1}$, with a total capacity of $i-1$. So the overload is at least $y$ there, and at least $w$ on $z_i$. In the same way it is at least $x+w$ in case B. It is also at least the total flow over all $z_j$, and only this flow costs less than in the best flow, by 2 per unit. So the excess is at least $\Lam-2$ times the overload, and the two cases together have at least $(\Lam-2)(y+w+x+w)\ge\Lam-2$. The node $a_i$ is $N$ hops from the starts of $q_0$ and $q_N$, but nodes can also learn from the flows of others. Every road between the $a$, $p$, $p'$ and $b$ joins nodes whose numbers differ by at most 1, and the flow of $a_j$ passes only nodes with the numbers $j-1$ and $j$. So $a_j,p_j,p'_j,b_j$ learn nothing of $q_0$ before round $j$. From the other end $a_j,b_j$ learn nothing of $q_N$ before round $N+1-j$, and $p_j,p'_j$ not before round $N-j$. So up to round $(N-1)/2$ the split of $a_i$ has the same law in both cases. Sum over the rounds $2,\dots,(N-1)/2$; one of the cases has at least half.

\emph{Merged circles.} Already for radius 1 all circles form one group, as those of $z_i$ and $z_{i+1}$ have $p_i$ in common. It contains $p_0$ and $p_N$, and the circles of the roads that start at $p'_N$ and $p'_0$ touch it. From $p_0$ to $p'_N$ there are $2N+1$ hops. Groups of larger radius contain this one and have at least the same wait. So the merged circles keep to $F$ in the rounds $0,\dots,2N$, with an excess of $N(\Lam-2)$ in each. The tree has this excess only in the rounds 0 and 1, so the ratio is at least $(2N+1)/2=m-1/2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:fast}}

\begin{proof}
\emph{Network of parts 1 and 4.} A way of $N$ roads leads from $v$ to $a$, the road $z$ from $a$ to $b$, and another way of $N+2$ roads from $v$ to $b$. All roads have length 1, and the vehicle goes from $v$ to $b$.

\emph{Part 1.} News goes on along the way of the vehicle and needs at most the driving time on each road, so it is at each later node not after the vehicle. For $\kappa>1$ let $N=1$ and let $z$ close at time 1, just when the vehicle comes to $a$. It is back at $v$ at time 2, before the news, which comes at time $1+\kappa$. So $v$ sends it to $a$ again.

\emph{Part 2.} Let $\Phi$ be the least time to the destination from the place of the vehicle, for the true state; on a road this is the rest of the road plus the least time from its end. While the vehicle is up to date and nothing changes, all nodes on its way have the news too, by part~1 or from the notes, so it follows a shortest way, and $\Phi$ falls by the time that passes. Now let it not be up to date. If it waits because its news shows no way, $\Phi$ does not change. If it enters an open road from $p$ to $p'$ of length $T$, then $\Phi(p')\le T+\Phi(p)$, since it could turn at $p'$. So on entering, $\Phi$ becomes at most $2T+\Phi(p)$ and then falls to $\Phi(p')$ while the time $T$ passes: over the whole road it rises by at most $T$. Changes on the way are counted in $J_i$. A vehicle becomes up to date only at a node, and if it stops being so on a road, $\Phi$ falls on the rest of this road. So apart from the jumps $\Phi$ rises by at most $U$ in the time $U$, and falls by the time that passes otherwise. At the end $\Phi=0$, so with travel time $\tau$ we have $0\le\Phi_0+\sum_iJ_i-(\tau-U)+U$.

At time $s$ after change $i$ the vehicle is at distance at most $y_i+s$ from the changed road. So a node that it visits then knows of the change if $s\ge\kappa(y_i+s)$, that is, $s\ge\kappa y_i/(1-\kappa)$. The vehicle is at a node at this time or at most $\ell$ later.

\emph{Part 3.} A node on the way with a drive of length $s$ left to the road knows of the closure at time $\kappa s$ at the latest, and the vehicle is there at time $d-s$. So it turns at the latest at the first node with $s\le d/(1+\kappa)$, after a drive of at most $\kappa d/(1+\kappa)+\ell$, and in any case after $d$. After a drive of $x$ it can go back on open roads, so its way from there takes at most $x$ plus the least time from the start. All later nodes know of the closure, by part~1 or from the note. Together it loses at most $2x$.

\emph{Part 4.} Let $z$ close in the moment the vehicle starts. A rule that loses nothing without a closure has to drive on without a stop as long as it knows of none. The first news reaches the node at distance $s$ from $a$ at time $\kappa s$, since the way over $b$ is longer, and the vehicle is there at time $N-s$. So it learns of the closure at the earliest after $\lceil\kappa N/(1+\kappa)\rceil$ roads, and the only open way leads back over $v$.

For the centre join two copies of the network at their nodes $b$ by a way of $M\ge2N/\kappa$ roads. The two nodes $b$ are $M$ apart, so in one copy both ends of the road $z$ are at distance at least $M/2$ from the centre. If this road closes, no instruction leaves the centre before the time $\kappa M/2\ge N$, so the vehicle of this copy drives to $a$ and loses at least $2N$.
\end{proof}

\section{Proof of Theorem~\ref{thm:queue}}

\begin{proof}
\emph{Equation~\eqref{eq:tail}.} In the queue the flow is $c$ and the density $K-c/w$; upstream of it both are $x$. The tail moves at the difference of the flows over that of the densities. As $x\le q$ means $x(1+w)\le Kw$, we have $x-c\le w(K-x-c/w)$, so $u\le w$.

\emph{Part 1, $v\ge w$.} While $s$ is not blocked, $E'(t)=R(t-d/v)$, with $R=x$ before time 0. This flow reaches $z$ after $d$ time units. A queue at the end of the stretch gives
\[
L(t)=\min_{t'\le t}\Bigl(E(t'-d)+\int_{t'}^tR\Bigr).
\]
Put $t_1=t-d/w$ and let $t'\le t_1$ attain the minimum for $L(t_1)$. Then
\[
E(t)-L(t_1)=\int_{t'-d}^{t}R(\theta-d/v)\,d\theta-\int_{t'}^{t_1}R
=\int_{t'-d-d/v}^{t-d/v}R-\int_{t'}^{t_1}R .
\]
As $v\ge w$, $t-d/v\ge t_1$, and $t'-d-d/v\le t'$. So the interval of the first integral contains that of the second, and the difference is at most $x$ times the difference of the lengths, which is $d+d/w$. Hence $E(t)-L(t_1)\le xd(1+1/w)=Kdx/q\le Kd$, and~\eqref{eq:storage} never stops the flow $R(t-d/v)$.

\emph{Part 1, $v<w$.} Let $R$ fall at time 0 and count from $E(0)=0$. Then $E(t)=xt$ up to $d/v$ and $xd/v+c(t-d/v)$ later, and $L(t)=-xd+ct$ for $t\ge0$. For $t\ge d/v>d/w$
\[
E(t)-L(t-d/w)=(x-c)\frac dv+xd+c\frac dw,
\]
which is at most $Kd$ if and only if $(x-c)/v\le K-x-c/w$, that is $u\le v$. Before $d/v$ the left side is smaller.

\emph{Part 2.} As long as $s_1$ is not blocked, all is free upstream of it, and the flow past $s_1$ falls by $b_i$ at the time $\tau_i=d_i/v+d_i-d_1$: the news needs $d_i/v$ to $s_i$, and the gap moves on with the traffic. So the number that has passed $s_1$, less $ct$, grows until the last $\tau_i$ and is then $\sum_ib_i\tau_i$. Up to $d_1/w$, \eqref{eq:storage} for the $d_1$ roads before $z$ holds as $x\le q$. From then on its left side less its right side does not fall, so it holds for all $t$ if and only if $\sum_ib_i\tau_i\le d_1(K-x-c/w)=\frac{d_1}u\sum_ib_i$. If all $\tau_i<d_1/w$, both are true, as $u\le w$.

\emph{Part 3.} Up to $d/u$ the stretch takes in $x$. At $d/u$ \eqref{eq:storage} becomes an equality, since then $(x-c)t=d(K-x-c/w)$, and $d/u\ge d/w$. From then on the stretch takes in $c$. Vehicles pass $s$ in order, and a share $x/(x+y)$ of them still wants to go to $z$, so the others pass $s$ at the rate $cy/x$ instead of $y$. At time $t$ up to $T$, $y(1-c/x)(t-d/u)$ of them are late. The integral over $t$ is the waiting time. With the junction of part 1 and $v\ge u$ the stretch takes in all that is sent, so nobody waits at $s$. The news needs $\ell_z/v$ to the centre, the answer $\ell_s/v$ to $s$.
\end{proof}